\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Fixed-Volume Shapes Minimizing the Sum of the First N Dirichlet Eigenvalues Converge to a Ball as N Grows},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dd}{\,d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\kb}[1]{\lvert #1\rangle\langle #1\rvert}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\re}{Re}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Per}{Per}

\title[Shapes with the smallest eigenvalue sums converge to a ball]{Fixed-Volume Shapes Minimizing the Sum of the First N Dirichlet Eigenvalues Converge to a Ball as N Grows}
\author{Dave Goel}
\subjclass[2020]{Primary 35P15; Secondary 35P20, 49Q10, 49R05}
\keywords{Dirichlet Laplacian, Riesz means, sums of eigenvalues, spectral shape optimization, Berezin--Li--Yau inequality, Weyl's law, two-term asymptotics, isoperimetric inequality, sets of finite perimeter}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25588727}{December 24, 2026, 05:00 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/ZJPLC.FHQNB}{mathpreprints.org/ZJPLC.FHQNB}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $d\ge2$ and $\gamma\ge1$. We prove that open sets $\Omega\subset\R^d$ of volume one that maximize the Riesz mean $\Tr(-\Delta_\Omega-\lambda)_-^\gamma=\sum_i(\lambda-\lambda_i(\Omega))_+^\gamma$ of the eigenvalues $\lambda_i(\Omega)$ of the Dirichlet Laplacian converge to a ball as $\lambda\to\infty$, in measure and up to translations. The same is true for sets that are maximizing up to an error $o(\lambda^{\gamma+(d-1)/2})$. This was known for convex sets and for disjoint unions of convex sets, and it was an open question for general open sets. The sets of volume one that minimize the sum of the first $j$ eigenvalues converge to a ball in the same sense, as $j\to\infty$. For all open sets of finite measure and $\lambda\ge\abs\Omega^{-2/d}$ we prove the inequality of Berezin, Li and Yau with a remainder of the optimal order $\lambda^{\gamma+(d-1)/2}\abs\Omega^{1-1/d}$. This was known for $\gamma\ge\frac32$, and it was an open question for $1\le\gamma<\frac32$. We also find two terms of the asymptotics of the supremum. The second one is a constant times the surface of the ball. For $\gamma\ge\frac32$ the constant is the one in Weyl's law, and for $1\le\gamma<\frac32$ it is given by a cell problem. The remainder is proved also for the sum of the first $j$ eigenvalues, and the two terms for its infimum. For the proof we write the difference to the first term of Weyl's law as the integral of a nonnegative function. For sequences with bounded surface-scaled excess, the corresponding rescaled measures have subsequential vague limits. Each such limit is at least a constant times the perimeter measure of the limiting set.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/ZJPLC.FHQNB}{mathpreprints.org/ZJPLC.FHQNB} and \href{https://github.com/david44hello/paper_dirichlet-optimal-shapes-converge-to-ball/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-24, 05:00 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25588727}{doi:10.5281/zenodo.25588727} (latest \href{https://doi.org/10.5281/zenodo.25588726}{25588726}) \textperiodcentered{} \href{https://github.com/david44hello/paper_dirichlet-optimal-shapes-converge-to-ball/tree/v1}{GitHub v1}
\item \textbf{2026-12-24, 11:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25597461}{doi:10.5281/zenodo.25597461} \textperiodcentered{} \href{https://github.com/david44hello/paper_dirichlet-optimal-shapes-converge-to-ball/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean~4 source: \url{https://github.com/david44hello/paper_dirichlet-optimal-shapes-converge-to-ball/tree/main/lean}}
\setcounter{footnote}{2}

\section{Results}
Let $d\ge2$. For a nonempty open set $\Omega\subset\R^d$ of finite measure let $-\Delta_\Omega$ be the Dirichlet Laplacian and $\lambda_1(\Omega)\le\lambda_2(\Omega)\le\dots$ its eigenvalues. For $\gamma\ge1$ and $\lambda>0$ let
\[
 S_\gamma(\Omega,\lambda)=\Tr(-\Delta_\Omega-\lambda)_-^\gamma=\sum_i(\lambda-\lambda_i(\Omega))_+^\gamma .
\]
We write $\dd p$ for the Lebesgue measure on $\R^d$ divided by $(2\pi)^d$ if the variable is a momentum, and $L_{\gamma,d}=\int(1-p^2)_+^\gamma\dd p$. The inequality of Berezin \cite{Berezin} and Li and Yau \cite{LY} is
\begin{equation}\label{eq:BLY}
 S_\gamma(\Omega,\lambda)\le L_{\gamma,d}\,\lambda^{\gamma+d/2}\,\abs\Omega .
\end{equation}
By Weyl's law it is an equality to leading order as $\lambda\to\infty$. If $\Omega$ is bounded and has a Lipschitz boundary, then Frank and Larson \cite{FL1}, see also \cite[Theorem 1.1]{FL2}, proved
\begin{equation}\label{eq:FL}
 S_\gamma(\Omega,\lambda)=L_{\gamma,d}\,\lambda^{\gamma+d/2}\,\abs\Omega-\tfrac14L_{\gamma,d-1}\,\lambda^{\gamma+(d-1)/2}\,\cH^{d-1}(\partial\Omega)+o\big(\lambda^{\gamma+(d-1)/2}\big) .
\end{equation}
This suggests that among the sets of volume one those with the largest $S_\gamma(\Omega,\lambda)$ are close to a ball for large $\lambda$. But the error term in \eqref{eq:FL} depends on $\Omega$, and an optimal set could have more and more structure on the scale $\lambda^{-1/2}$ of the wave length. Let $B$ be the ball with center $0$ and volume $1$, and let $\Per(E)$ be the perimeter of a measurable set $E$ in the sense of De Giorgi.

\begin{theorem}[Remainder for all open sets]\label{thm:remainder}
Let $d\ge2$ and $\gamma\ge1$. There is $c>0$, depending only on $d$ and $\gamma$, such that for all nonempty open sets $\Omega\subset\R^d$ of finite measure, all $\lambda>0$ and all $j\ge1$
\begin{gather}
 S_\gamma(\Omega,\lambda)\le L_{\gamma,d}\,\lambda^{\gamma+d/2}\,\abs\Omega-c\,\lambda^\gamma\min\Big(\lambda^{d/2}\abs\Omega,\ \big(\lambda^{d/2}\abs\Omega\big)^{1-1/d}\Big),\label{eq:rem1}\\
 \lambda_1(\Omega)+\dots+\lambda_j(\Omega)\ge\abs\Omega^{-2/d}\big(K_d\,j^{1+2/d}+c\,j^{1+1/d}\big) .\label{eq:rem2}
\end{gather}
Here $K_d=\frac d{d+2}\,\rho_1^{-2/d}$ and $\rho_1=\int\one(p^2<1)\dd p$.
\end{theorem}

By \eqref{eq:FL} the second terms have the optimal order. For $\gamma\ge\frac32$ remainders of this order are known for all open sets of finite measure. Weidl \cite{Weidl} proved one that contains the measure of the projection of a part of the set, see also \cite{GLW}, and Geisinger and Weidl \cite[Section 6]{GW} proved \eqref{eq:rem1} with an explicit constant if $\gamma\ge\frac32$ and $\gamma+\frac{d-1}2\ge3$. It was stated as an open question in \cite{Weidl,GLW} whether there are such remainders for $1\le\gamma<\frac32$. Theorem~\ref{thm:remainder} gives a positive answer. For $\gamma=1$ a remainder of the optimal order was known for convex sets \cite{FL1}, and one of almost this order for polygons and for other sets in $\R^2$ with conditions on the boundary \cite{KVW}. For all open sets of finite measure and all $\gamma\ge1$ Frank, Larson and Pfeiffer \cite{FLP} proved that the right side of \eqref{eq:BLY} can be multiplied by a factor $1-ce^{-c'\lambda^{1/2}\abs\Omega^{1/d}}$. For the sum of the first $j$ eigenvalues of a bounded open set Wang and Xie \cite{WX} proved a remainder of order $j$ with an explicit constant. At a fixed volume, the best constants for large $\lambda$ and $j$ are given by the next two theorems.

\begin{theorem}\label{thm:main}
Let $d\ge2$ and $\gamma\ge1$. There is a number $s_{\gamma,d}$ with $0<s_{\gamma,d}\le\frac14L_{\gamma,d-1}$ and the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item As $\lambda\to\infty$
\[
 \sup_{\abs\Omega=1}S_\gamma(\Omega,\lambda)=L_{\gamma,d}\,\lambda^{\gamma+d/2}-s_{\gamma,d}\,\Per(B)\,\lambda^{\gamma+(d-1)/2}+o\big(\lambda^{\gamma+(d-1)/2}\big) .
\]
\item Let $\Omega_\lambda$ be open sets of volume $1$ with $S_\gamma(\Omega_\lambda,\lambda)\ge\sup_{\abs\Omega=1}S_\gamma(\Omega,\lambda)-o(\lambda^{\gamma+(d-1)/2})$. Then
\[
 \inf_{y\in\R^d}\abs{\Omega_\lambda\triangle(B+y)}\longrightarrow0\qquad(\lambda\to\infty) .
\]
\item If $\gamma\ge\frac32$, then $s_{\gamma,d}=\frac14L_{\gamma,d-1}$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:sum}
Let $d\ge2$ and let $M_j$ be the infimum of $\lambda_1(\Omega)+\dots+\lambda_j(\Omega)$ over all open sets $\Omega$ of volume $1$. As $j\to\infty$
\[
 M_j=K_d\,j^{1+2/d}+s_{1,d}\,\Per(B)\,(j/\rho_1)^{1+1/d}+o\big(j^{1+1/d}\big) .
\]
If $\Omega_j$ are open sets of volume $1$ with $\lambda_1(\Omega_j)+\dots+\lambda_j(\Omega_j)\le M_j+o(j^{1+1/d})$, then $\inf_y\abs{\Omega_j\triangle(B+y)}\to0$.
\end{theorem}

For convex sets the convergence to a ball was proved by Frank and Larson \cite{FL1,FLc}, and also for disjoint unions of convex sets \cite{FL3}, after earlier results by Larson \cite{Larson}. For general open sets it was stated as an open question in \cite{FL1,FL2,FL3}. For the sum of the first $j$ eigenvalues at a fixed volume Freitas \cite{Freitas} proved the first term of the asymptotics. Minimizers exist in the class of quasi-open sets \cite{Bucur,MP}. The theorems also hold for this class, because a quasi-open set $A$ of finite measure is contained in open sets $G$ for which $\abs{G\setminus A}$ is arbitrarily small, and $S_\gamma(A,\lambda)\le S_\gamma(G,\lambda)$. For a sequence with $\lambda\to\infty$ we choose $\abs{G\setminus A}=o(\lambda^{-1/2})$, and then the first terms of the two sets differ by $o(\lambda^{\gamma+(d-1)/2})$. For the fixed-volume assertions, normalize $G$ by a dilation. If $\abs A=1$ and $\delta=\abs{G\setminus A}$, this changes its Riesz mean by at most $C\delta\lambda^{\gamma+d/2}$. For eigenvalue sums choose instead $\delta=o(j^{-1/d})$. Open recovery sets already belong to the quasi-open class. For a single eigenvalue $\lambda_j$, which corresponds to $\gamma=0$, already the first term of the asymptotics is related to the conjecture of P\'olya, and our method does not apply.

We obtain the theorems from a lower semicontinuity of the second term. It holds for all sequences of open sets and is of interest already for a constant sequence.

\begin{theorem}\label{thm:lsc}
Let $d\ge2$ and $\gamma\ge1$. Let $\lambda_n\to\infty$ and let $\Omega_n$ be open sets with bounded volumes and $\one_{\Omega_n}\to\one_E$ in $L^1_{\rm loc}(\R^d)$. Then
\[
 \limsup_{n\to\infty}\ \lambda_n^{-\gamma-(d-1)/2}\Big(S_\gamma(\Omega_n,\lambda_n)-L_{\gamma,d}\,\lambda_n^{\gamma+d/2}\,\abs{\Omega_n}\Big)\le-s_{\gamma,d}\,\Per(E) .
\]
In particular, for every open set $\Omega$ of finite measure and every $\gamma\ge\frac32$
\[
 \limsup_{\lambda\to\infty}\ \lambda^{-\gamma-(d-1)/2}\Big(S_\gamma(\Omega,\lambda)-L_{\gamma,d}\,\lambda^{\gamma+d/2}\,\abs\Omega\Big)\le-\tfrac14L_{\gamma,d-1}\,\Per(\Omega) .
\]
\end{theorem}

The right side is $-\infty$ if the perimeter is infinite. We do not know whether $s_{\gamma,d}=\frac14L_{\gamma,d-1}$ for $1\le\gamma<\frac32$. If this is not the case for some $\gamma$, then \eqref{eq:FL} shows that no fixed bounded set with a Lipschitz boundary is nearly optimal for all large $\lambda$, and we expect that nearly optimal sets have a boundary with structure on the scale $\lambda^{-1/2}$. The theorems say that also in this case they are close to a ball. The convergence is in measure. For nearly optimal sets it can not be improved to a convergence in the Hausdorff distance, because one can add small sets far away. The same is true for the Hausdorff distance of the complements, because one can remove a point from a set without a change of its eigenvalues. The question in \cite{FL3} is also about $0\le\gamma<1$ and about the Neumann Laplacian. Our method does not give results in these cases.

\subsection*{Idea of the proof}
We scale $\lambda$ to one, so the sets have a large volume $R^d$. Let $\Gamma$ be the spectral projection of $-\Delta_\Omega$ for energies below one. The proof of \eqref{eq:BLY} by Berezin, Li and Yau shows that $L_{1,d}\abs\Omega-S_1(\Omega,1)$ is the integral over $x$ of a nonnegative function $\cD(x)$. We use three facts. First, the integral of $\cD$ controls the measure of $\Omega\triangle(\Omega+z)$ for $\abs z\le1$, and this gives compactness. Second, for smooth functions $f$ that vary on the scale $R$ the integral of $f\cD$ is equal to an energy that is localized with $f$, up to an error of order $R^{d-2}\log R$, which is smaller than the surface $R^{d-1}$. Third, in the localized problem one can add states in the same region: if $\varphi^2+\psi^2\le1$, then $\varphi\Gamma\varphi$ and $\psi F\psi$ have a sum that is again between $0$ and $1$, where $F$ is the projection for the whole space. So near a point of the reduced boundary of the limit set we can cut out a cube and complete the state to one that has a flat boundary outside of the cube. The energy per area of such states is at least $s_{\gamma,d}$ by definition. The isoperimetric inequality completes the proof. For $\gamma\ge\frac32$ we compare with one-dimensional problems in the direction of the normal, as Weidl did in \cite{Weidl}. This uses the inequality of Laptev and Weidl \cite{LW} with sharp constants for operator-valued potentials.

\medskip\noindent\textbf{Conventions.} $C,c>0$ are constants that depend only on $d$ and $\gamma$, if nothing else is said, and may change from line to line. We write $\abs x$ for the Euclidean norm. Functions in $H^1_0(\Omega)$ are extended by zero.

\section{The excess and its density}\label{sec:excess}
\subsection{The excess}
For $0<\theta\le1$ let $e_\theta(p)=p^2-\theta$, $g_{\theta,\pm}=((e_\theta)_\pm)^{1/2}$ and $L_\theta=\int(e_\theta)_-\dd p=\theta^{1+d/2}L_{1,d}$. We use the same letters for the operators with these symbols. Let $\Omega$ be open with $\abs\Omega<\infty$. We also write $\one_\Omega$ for the operator of multiplication. We call an operator $\Gamma$ in $L^2(\R^d)$ \emph{admissible} for $\Omega$ if $0\le\Gamma\le\one_\Omega$ and
\[
 \Gamma=\sum_l\nu_l\kb{G_l},\qquad\nu_l\ge0,\quad G_l\in H^1_0(\Omega)\text{ orthonormal},\qquad\sum_l\nu_l\big(1+\norm{\nabla G_l}^2\big)<\infty .
\]
Let $\rho=\sum_l\nu_l\abs{G_l}^2$, $t=\sum_l\nu_l\abs{\nabla G_l}^2$, and
\[
 \cX_\theta(\Gamma,\Omega)=\int\big(t-\theta\rho+L_\theta\one_\Omega\big)\dd x .
\]
By the variational principle $\cX_\theta(\Gamma,\Omega)\ge L_\theta\abs\Omega-\Tr(-\Delta_\Omega-\theta)_-$, with equality for the spectral projection $\Gamma^\theta_\Omega=\one(-\Delta_\Omega<\theta)$. Since $L_\theta\abs\Omega=\Tr g_{\theta,-}\one_\Omega g_{\theta,-}$,
\begin{equation}\label{eq:excess}
 \cX_\theta(\Gamma,\Omega)=\int\cD_\theta(x)\dd x,\qquad\cD_\theta(x)=\big(g_{\theta,+}\Gamma g_{\theta,+}\big)(x,x)+\big(g_{\theta,-}(\one_\Omega-\Gamma)g_{\theta,-}\big)(x,x)\ge0 .
\end{equation}
In particular this is not negative, and this proves \eqref{eq:BLY} for $\gamma=1$. For the other values of $\gamma$ let $m_1$ be the point measure at $\theta=1$, and for $\gamma>1$ let $m_\gamma$ be the measure $\gamma(\gamma-1)(1-\theta)^{\gamma-2}\dd\theta$ on $(0,1)$. It has the mass $\gamma$, and
\[
 (1-E)_+^\gamma=\int(\theta-E)_+\dd m_\gamma(\theta)\qquad(E\ge0) .
\]
So $S_\gamma(\Omega,1)=\int\Tr(-\Delta_\Omega-\theta)_-\dd m_\gamma(\theta)$, $L_{\gamma,d}=\int L_\theta\dd m_\gamma(\theta)$, and
\begin{equation}\label{eq:Xgamma}
 \cX_\gamma(\Omega):=L_{\gamma,d}\abs\Omega-S_\gamma(\Omega,1)=\int\cX_\theta(\Gamma_\Omega^\theta,\Omega)\dd m_\gamma(\theta) .
\end{equation}
It will be clear from the context whether the index is $\theta$ or $\gamma$. By scaling
\begin{equation}\label{eq:scaling}
 S_\gamma(\Omega,\lambda)-L_{\gamma,d}\,\lambda^{\gamma+d/2}\abs\Omega=-\lambda^\gamma\,\cX_\gamma(\lambda^{1/2}\Omega) .
\end{equation}

\begin{lemma}\label{lem:surface}
Let $V(\Omega)=\int_{\abs z\le1}\abs{\Omega\triangle(\Omega+z)}\dd z$. For $\frac12\le\theta\le1$ and all admissible $\Gamma$ we have $\cX_\theta(\Gamma,\Omega)\ge c\,V(\Omega)$. So $\cX_\gamma(\Omega)\ge c\,V(\Omega)$.
\end{lemma}
\begin{proof}
Let $e_p(x)=e^{ip\cdot x}$ and $p^2<\theta<k^2$. We have $\ip{e_k}{\one_\Omega e_p}=\ip{e_k}{(\one_\Omega-\Gamma)e_p}+\ip{e_k}{\Gamma e_p}$, where all operators act on functions on $\Omega$. So
\[
 \abs{\ip{e_k}{\one_\Omega e_p}}^2\le2\abs{\ip{e_k}{(\one_\Omega-\Gamma)e_p}}^2+2\abs{\ip{e_k}{\Gamma e_p}}^2 .
\]
We multiply this by $\min(\theta-p^2,k^2-\theta)$ and integrate over $p$ and $k$. For the first term on the right side we use the bound $\theta-p^2$, and the integral over $k$ gives $\norm{(\one_\Omega-\Gamma)e_p}^2$. Since $(\one_\Omega-\Gamma)^2\le\one_\Omega-\Gamma$, the result is at most $2\Tr g_{\theta,-}(\one_\Omega-\Gamma)g_{\theta,-}$. In the same way the second term gives at most $2\Tr g_{\theta,+}\Gamma g_{\theta,+}$. Since $\ip{e_k}{\one_\Omega e_p}=\hat\one_\Omega(k-p)$,
\[
 2\,\cX_\theta(\Gamma,\Omega)\ge\int J_\theta(K)\,\abs{\hat\one_\Omega(K)}^2\dd K,
\]
with
\[
 J_\theta(K)=\int\one\big(p^2<\theta<(p+K)^2\big)\,\min\big(\theta-p^2,(p+K)^2-\theta\big)\dd p .
\]
We have $J_\theta(K)\ge c\min(K^2,1)$. For small $\abs K$ we consider the $p$ with $p\cdot K\ge\frac12\theta^{1/2}\abs K$ and $0<\theta-p^2\le\frac14\theta^{1/2}\abs K$. For them $(p+K)^2-\theta\ge\frac34\theta^{1/2}\abs K$, and the integral of $\theta-p^2$ over this set is at least $cK^2$. For large $\abs K$ all $p$ with $p^2\le\frac\theta2$ contribute at least $\frac\theta2$, and for the other $K$ the claim follows by continuity. Finally
\[
 \abs{\Omega\triangle(\Omega+z)}=\int2\big(1-\cos(K\cdot z)\big)\abs{\hat\one_\Omega(K)}^2\dd K\le C\int\min(K^2,1)\abs{\hat\one_\Omega(K)}^2\dd K\qquad(\abs z\le1) .
\]
The last statement follows because $m_\gamma([\frac12,1])>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:remainder}]
Let $k\ge1$ be the smallest integer for which the ball $B_k(0)$ has at least the volume $2\abs\Omega$. The integral of $\abs{\Omega\cap(\Omega+z)}$ over all $z$ is $\abs\Omega^2$. So the mean of $\abs{\Omega\triangle(\Omega+z)}=2\abs\Omega-2\abs{\Omega\cap(\Omega+z)}$ over $\abs z\le k$ is at least $\abs\Omega$. We have $\abs{\Omega\triangle(\Omega+kz)}\le k\abs{\Omega\triangle(\Omega+z)}$, and therefore
\begin{equation}\label{eq:Vlower}
 V(\Omega)\ge\frac{c\,\abs\Omega}k\ge c\,\min\big(\abs\Omega,\abs\Omega^{1-1/d}\big) .
\end{equation}
With Lemma~\ref{lem:surface} and \eqref{eq:scaling} this proves \eqref{eq:rem1}. For \eqref{eq:rem2} let $\Lambda=(j/(\rho_1\abs\Omega))^{2/d}$. We have $L_{1,d}=\frac2{d+2}\rho_1$, and so $\Lambda j-L_{1,d}\Lambda^{1+d/2}\abs\Omega=K_d\abs\Omega^{-2/d}j^{1+2/d}$. Since $\sum_{i\le j}(\Lambda-\lambda_i(\Omega))\le S_1(\Omega,\Lambda)$, \eqref{eq:rem1} gives
\[
 \sum_{i\le j}\lambda_i(\Omega)\ge\Lambda j-S_1(\Omega,\Lambda)\ge K_d\abs\Omega^{-2/d}j^{1+2/d}+c\,\Lambda\,\min\big(j/\rho_1,(j/\rho_1)^{1-1/d}\big) ,
\]
and the last term is at least $c\abs\Omega^{-2/d}j^{1+1/d}$ with another constant $c$, since $j\ge1$.
\end{proof}

\subsection{The local energy}
For a real bounded Lipschitz function $f$ let
\[
 \cB_\theta(f)=\int\Big(f\,\big(t-\theta\rho+L_\theta\one_\Omega\big)+\tfrac12\nabla f\cdot\nabla\rho\Big)\dd x .
\]
This is linear in $f$. If $\varphi$ is a real bounded Lipschitz function and $\abs\varphi\le1$, then $\varphi\Gamma\varphi$ is admissible for $\Omega\cap\{\varphi\ne0\}$. Its density is $\varphi^2\rho$, and the density of its kinetic energy is $t_\varphi=\varphi^2t+\frac12\nabla\varphi^2\cdot\nabla\rho+\abs{\nabla\varphi}^2\rho$. So
\begin{equation}\label{eq:IMS}
 \int\big(t_\varphi-\theta\varphi^2\rho+L_\theta\varphi^2\one_\Omega\big)\dd x=\cB_\theta(\varphi^2)+\int\abs{\nabla\varphi}^2\rho\dd x .
\end{equation}

\begin{lemma}\label{lem:local}
Let $C_0>0$ and let $\cF$ be a bounded set of real functions in $C_c^\infty(B_1(0))$. Let $R\ge2$, $0<\theta\le1$, $\abs\Omega\le C_0R^d$, and let $\Gamma$ be admissible for $\Omega$ with $\int(\rho+t)\dd x\le C_0R^d$. Then for all $f\in\cF$ and $f_R(x)=f(x/R)$
\[
 \Big|\int f_R\,\cD_\theta\dd x-\cB_\theta(f_R)\Big|\le C\,R^{d-2}\log R ,
\]
where $C$ depends on $d$, $C_0$ and $\cF$.
\end{lemma}
\begin{proof}
Let $f\in C_c^\infty$ be real and let $g$ be one of the operators $g_{\theta,\pm}$. We have $gfg=\frac12(fg^2+g^2f)-\frac12[[f,g],g]$ in the sense of quadratic forms on $H^1$. Since $g_{\theta,+}^2-g_{\theta,-}^2=-\Delta-\theta$, the sum of the terms with $g^2$ is
\begin{align*}
 &\sum_l\nu_l\Big(\re\ip{\nabla(fG_l)}{\nabla G_l}-\theta\ip{fG_l}{G_l}\Big)+\re\Tr f\,g_{\theta,-}^2\,\one_\Omega\\
 &\qquad=\int\Big(f\,(t-\theta\rho)+\tfrac12\nabla f\cdot\nabla\rho\Big)\dd x+L_\theta\int_\Omega f\dd x=\cB_\theta(f) ,
\end{align*}
because the kernel of $g_{\theta,-}^2$ on the diagonal is $L_\theta$. Therefore
\[
 \int f\cD_\theta\dd x-\cB_\theta(f)=-\tfrac12\Tr\,[[f,g_{\theta,+}],g_{\theta,+}]\,\Gamma-\tfrac12\Tr\,[[f,g_{\theta,-}],g_{\theta,-}]\,(\one_\Omega-\Gamma) .
\]
Let $G=\Gamma$ if $g=g_{\theta,+}$, and $G=\one_\Omega-\Gamma$ if $g=g_{\theta,-}$. Let $\hat f(q)=\int e^{-iq\cdot x}f(x)\dd x$ and $m_q(p)=(g(p+q)-g(p))^2$. In the momentum representation $[[f,g],g]$ has the kernel $\hat f(p-p')(g(p)-g(p'))^2$. So it is the integral of $\hat f(q)e^{iq\cdot x}m_q$ over $q$. By the Cauchy--Schwarz inequality for the Hilbert--Schmidt norm, and since $e^{iq\cdot x}m_qe^{-iq\cdot x}=m_{-q}$,
\[
 \big|\Tr\,[[f,g],g]\,G\big|\le\int\abs{\hat f(q)}\,\big(\Tr m_qG\big)^{1/2}\big(\Tr m_{-q}G\big)^{1/2}\dd q .
\]
We claim that
\begin{equation}\label{eq:mq}
 \Tr m_qG\le CR^d\,\min(q^2,1)\Big(1+\log\frac1{\min(\abs q,1)}+q^2\Big) .
\end{equation}
The function $p\mapsto G(p,p)=\ip{e_p}{Ge_p}$ is between $0$ and $\abs\Omega\le CR^d$. By $\abs{\sqrt a-\sqrt b}^2\le\min(\abs{a-b},\abs{a-b}^2/a)$ we have
\[
 m_q(p)\le\min\Big(2\abs p\abs q+q^2,\ \frac{(2\abs p\abs q+q^2)^2}{\abs{p^2-\theta}}\Big)
\]
if $p^2-\theta$ has the sign for which $g(p)\neq0$, and otherwise the first bound holds, and $m_q(p)$ is zero unless $\abs{p^2-\theta}\le2\abs p\abs q+q^2$. Let $\abs q\le1$. The measure of the $p$ with $\abs p\le4$ and $\abs{p^2-\theta}\le\delta$ is at most $C\delta$. So the integral of $m_q$ over $\abs p\le4$ is at most $Cq^2(1+\log\frac1{\abs q})$. For $\abs p\ge4$ we have $m_q(p)\le Cq^2$ if $g=g_{\theta,+}$, and we use $\Tr\Gamma\le CR^d$, and $m_q(p)=0$ if $g=g_{\theta,-}$. For $\abs q\ge1$ we use $m_q(p)\le C(1+p^2+q^2)$ and the bound for $\int t$ if $g=g_{\theta,+}$, and $\int m_q\dd p\le C$ if $g=g_{\theta,-}$. This proves \eqref{eq:mq}. We have $\hat f_R(q)=R^d\hat f(Rq)$, and so
\[
 \int\abs{\hat f_R(q)}\,\min(q^2,1)\Big(1+\log\frac1{\min(\abs q,1)}+q^2\Big)\dd q\le CR^{-2}\log R
\]
uniformly for $f\in\cF$. This proves the lemma.
\end{proof}

By a change of $R$ by a constant factor, the lemma also holds for bounded sets $\cF$ in $C_c^\infty(B_r(0))$ for every $r$, with a constant that depends on $r$.

For the spectral projections $\Gamma=\Gamma_\Omega^\theta$ the assumptions of the lemma hold if $\abs\Omega\le CR^d$. In fact, $\one(E<\theta)\le e\cdot e^{-E/\theta}$, and the heat kernel of $-\Delta_\Omega$ is at most the one of the whole space, so
\begin{equation}\label{eq:rho}
 \rho\le C,\qquad\int t\dd x\le\theta\int\rho\dd x\le C\abs\Omega .
\end{equation}

\section{The surface energy}\label{sec:cells}
\subsection{Cells}
Let $F_\theta=\one(-\Delta<\theta)$ in $L^2(\R^d)$. Its density is the constant $\rho_\theta=\theta^{d/2}\rho_1$, the density of its kinetic energy is a constant $t_\theta$ with $t_\theta-\theta\rho_\theta+L_\theta=0$, and its current is zero. So for a Lipschitz function $\psi$ with compact support the operator $\psi F_\theta\psi$ has the densities
\begin{equation}\label{eq:sea}
 \rho=\psi^2\rho_\theta,\qquad t=\psi^2t_\theta+\abs{\nabla\psi}^2\rho_\theta,\qquad t-\theta\rho+L_\theta\psi^2=\rho_\theta\abs{\nabla\psi}^2 .
\end{equation}
For functions $\psi$ without compact support we use these densities as well.

Let $\cH=\{x_d<0\}$, $\psi_0(x)=\min(1,(-x_d)_+)$ and $Q_S=(-S,S)^d$. A \emph{cell} of size $S\ge1$ consists of an open set $O$, a Lipschitz function $\psi$ on $\R^d$ with $0\le\psi\le1$ and $\psi=0$ outside of $O$, and a strongly measurable family of operators $\Gamma'_\theta$, $0<\theta\le1$, with the following properties. There is a compact set $K\subset Q_S$ such that $O=\cH$ and $\psi=\psi_0$ outside of $K$. The $\Gamma_\theta'$ are admissible for a bounded open subset of $O$, they vanish outside of $K$, and $0\le\Gamma_\theta'\le(1-\psi^2)\one_O$. We consider the operators
\[
 \Gamma_\theta=\Gamma'_\theta+\psi F_\theta\psi ,
\]
which satisfy $0\le\Gamma_\theta\le\one_O$. Let $\rho$ and $t$ be the sums of the densities of the two terms. The energy of the cell is
\[
 \Sigma=\int\int_{Q_S}\big(t-\theta\rho+L_\theta\one_O\big)\dd x\dd m_\gamma(\theta),\qquad\text{and}\qquad s_{\gamma,d}=\inf\frac\Sigma{(2S)^{d-1}} ,
\]
where the infimum is taken over all cells of all sizes $S\ge1$ for which the integral converges. By \eqref{eq:sea} the integrand is zero outside of $K$, except in the layer $-1<x_d<0$, where it is $\rho_\theta+L_\theta(1-\psi_0^2)$. We call this a wall. The cell with $K=\emptyset$ shows that $s_{\gamma,d}<\infty$.

\begin{lemma}\label{lem:polytope}
Let $\Pi$ be a bounded convex open polytope. For every cell there is a constant $C$, depending on the cell and on $\Pi$, such that for all $R\ge1$ there are an open set $\Omega_R$ with $\abs{\Omega_R\triangle R\Pi}\le CR^{d-1}$ and admissible operators $\Gamma_\theta$ for $\Omega_R$ with
\[
 \int\cX_\theta(\Gamma_\theta,\Omega_R)\dd m_\gamma(\theta)\le\frac\Sigma{(2S)^{d-1}}\,\Per(\Pi)\,R^{d-1}+CR^{d-2} .
\]
Moreover, $\Omega_R$ and $R\Pi$ are equal at distances of more than $C$ from $\partial(R\Pi)$, and $\abs{\Tr\Gamma_1-\rho_1\abs{R\Pi}}\le CR^{d-1}$ if $\gamma=1$. For the cell with $K=\emptyset$ we have $\Omega_R=R\Pi$.
\end{lemma}
\begin{proof}
Let $\Psi(x)=\min(1,\dist(x,\R^d\setminus R\Pi))$. The operators $\Psi F_\theta\Psi$ are admissible for $R\Pi$. Near a face, and away from the other faces, $\Psi$ is the function $\psi_0$ in rotated coordinates. On every face we take a cubic grid of side $2S$ and all cubes of the grid with a distance of at least $C$ from the relative boundary of the face. We regard them as the middle sections of $d$-dimensional cubes $Q_i$ of side $2S$. These are disjoint if $C$ is large, and in $Q_i$ we replace $R\Pi$ and $\Psi$ by the set and the function of the rotated cell, and we add the operators $\Gamma'_{\theta,i}$ of the cell. The new operators $\Gamma_\theta=\sum_i\Gamma'_{\theta,i}+\Psi F_\theta\Psi$, with the new function $\Psi$, satisfy
\[
 0\le\Gamma_\theta\le\sum_i(1-\Psi^2)\one_{Q_i\cap\Omega_R}+\Psi^2\le\one_{\Omega_R} .
\]
The densities $\rho$ and $t$ are the sums of the densities of the terms. The $Q_i$ cover the faces up to a total area of at most $CR^{d-2}$. So their number is $(2S)^{1-d}\,\Per(\Pi)R^{d-1}+O(R^{d-2})$, and in every $Q_i$ the integral of the energy is $\Sigma$, which could still be negative at this point. By \eqref{eq:sea} the density of the energy is zero in the rest of $\R^d$, except in the walls at the parts of the faces that are not covered. The other claims are clear.
\end{proof}

\begin{lemma}\label{lem:positive}
$s_{\gamma,d}>0$. For every bounded convex polytope $\Pi$ and every $\xi>0$ there are open sets $\Omega_R$ with $\abs{\Omega_R\triangle R\Pi}\le CR^{d-1}$ and
\[
 \cX_\gamma(\Omega_R)\le(s_{\gamma,d}+\xi)\,\Per(\Pi)\,R^{d-1}+CR^{d-2} ,
\]
where $C$ depends on $\Pi$ and $\xi$.
\end{lemma}
\begin{proof}
The second claim follows from Lemma~\ref{lem:polytope} and the variational principle. For the first one let $\Pi=(0,1)^d$ and take the sets $\Omega_R$ of Lemma~\ref{lem:polytope} for an arbitrary cell. For $\abs z\le1$, $z\ne0$, let $k$ be the smallest integer with $k\abs z\ge4\sqrt d\,R$. If $R$ is large, then $\Omega_R$ and $\Omega_R+kz$ are disjoint, and since $\Omega_R\triangle(\Omega_R+kz)$ is contained in the union of the sets $(\Omega_R\triangle(\Omega_R+z))+iz$, $0\le i<k$,
\[
 \abs{\Omega_R\triangle(\Omega_R+z)}\ge\frac{2\abs{\Omega_R}}k\ge c\,\abs z\,R^{d-1} .
\]
By Lemma~\ref{lem:surface} $\cX_\gamma(\Omega_R)\ge c'R^{d-1}$ for large $R$, where $c'$ depends only on $d$ and $\gamma$. So Lemma~\ref{lem:polytope} gives $2d\,\Sigma\ge c'(2S)^{d-1}$ for every cell.
\end{proof}

\begin{lemma}\label{lem:flat}
If $\gamma\ge\frac32$, then $s_{\gamma,d}\ge\frac14L_{\gamma,d-1}$.
\end{lemma}
\begin{proof}
We use the argument of Weidl \cite{Weidl} with sections. Let $\Omega$ be open with finite measure. We write $x=(x',x_d)$, and let $\Omega(x')\subset\R$ be the section of $\Omega$ at $x'\in\R^{d-1}$. For $u\in H^1_0(\Omega)$ the function $u(x',\cdot)$ belongs to $H^1_0(\Omega(x'))$ for almost every $x'$. So on $H^1_0(\Omega)$ the form of $-\Delta_\Omega-1$ is at least the one of $-\Delta_{x'}\otimes1-W(x')$, where $W(x')=(-\partial_d^2-1)_-$ for the Dirichlet problem on $\Omega(x')$, extended by zero to $L^2(\R)$. By the inequality of Laptev and Weidl \cite[Theorem 3.1]{LW}, which holds for $\gamma\ge\frac32$ and operator-valued potentials with the constant $L_{\gamma,d-1}$,
\[
 S_\gamma(\Omega,1)\le L_{\gamma,d-1}\int_{\R^{d-1}}\Tr W(x')^\beta\dd x',\qquad\beta=\gamma+\tfrac{d-1}2 .
\]
Here $\dd x'$ is the Lebesgue measure. We have $L_{\gamma,d}=L_{\gamma,d-1}L_{\beta,1}$. If $\Omega(x')$ has components of the lengths $l_k$, then $L_{\beta,1}\abs{\Omega(x')}-\Tr W(x')^\beta=\sum_kf(l_k)$ with
\[
 f(l)=\frac l\pi\int_0^1(1-u^2)^\beta\dd u-\sum_{n\ge1}\Big(1-\frac{\pi^2n^2}{l^2}\Big)_+^\beta .
\]
This is the difference of an integral and a Riemann sum for a decreasing function. So $f\ge0$, and $f(l)\to\frac12$ as $l\to\infty$ by the Euler--Maclaurin formula. We get
\begin{equation}\label{eq:slices}
 \cX_\gamma(\Omega)\ge L_{\gamma,d-1}\int_{\R^{d-1}}\sum_kf(l_k(x'))\dd x' .
\end{equation}
Now let $0<h<1$, $\Pi=(0,1)^{d-1}\times(0,h)$, and let $\Omega_R$ be the sets in Lemma~\ref{lem:polytope} for a cell. If $x'\in(0,R)^{d-1}$ has a distance of more than $C$ from the boundary of this cube, then the section $\Omega_R(x')$ contains the interval $(C,hR-C)$. So one of its components has a length of at least $hR-2C$. As $R\to\infty$, \eqref{eq:slices} and Lemma~\ref{lem:polytope} give
\[
 \tfrac12L_{\gamma,d-1}\le\frac\Sigma{(2S)^{d-1}}\,\Per(\Pi)=\frac\Sigma{(2S)^{d-1}}\,\big(2+2(d-1)h\big) .
\]
With $h\to0$ this proves the claim.
\end{proof}

\subsection{A cube at a flat piece of the boundary}
\begin{lemma}\label{lem:cube}
Let $\Omega$ be open with $\abs\Omega<\infty$ and $\Gamma_\theta=\Gamma_\Omega^\theta$. Let $S\ge4w\ge4$, $\delta(x)=S-\max_i\abs{x_i}$, and let $\varphi=\sin(\frac\pi2\min(1,(\delta/w-1)_+))$. So $\varphi=0$ for $\delta\le w$ and $\varphi=1$ for $\delta\ge2w$. Then
\[
 s_{\gamma,d}\,(2S)^{d-1}\le\int\cB_\theta(\varphi^2)\dd m_\gamma(\theta)+C\,\frac{S^{d-1}}w+C\,\big|\{0<\delta<2w\}\cap(\Omega\triangle\cH)\big|+C\,w\,S^{d-2} .
\]
\end{lemma}
\begin{proof}
Let $\psi=(1-\varphi^2)^{1/2}\psi_0$, $O=(\Omega\cap\{\varphi\ne0\})\cup\{\psi\ne0\}$, $\Gamma'_\theta=\varphi\Gamma_\theta\varphi$ and $K=\{\delta\ge w\}$. Then $\varphi^2+\psi^2\le1$, and these are the data of a cell of size $S$. We integrate its energy over $Q_S$. By \eqref{eq:IMS} and \eqref{eq:sea} it is
\[
 \cB_\theta(\varphi^2)+\int\abs{\nabla\varphi}^2\rho\dd x+\rho_\theta\int_{Q_S}\abs{\nabla\psi}^2\dd x+L_\theta\int_{Q_S}\big(\one_O-\varphi^2\one_\Omega-\psi^2\big)\dd x .
\]
The functions $\varphi$ and $(1-\varphi^2)^{1/2}$ have gradients of at most $\frac Cw$, which vanish outside of $\{w\le\delta\le2w\}$. Since $\rho\le C$, the second term is at most $CS^{d-1}/w$. The third one is at most $CS^{d-1}/w$ plus $C$ times the volume of $\{0<\delta<2w,\,-1<x_d<0\}$, which is at most $CwS^{d-2}$. The integrand in the last term is zero for $\delta\ge2w$. For $\delta<2w$ it is zero at the points of $\Omega$ with $x_d\le-1$, and it is at most $1$ at the other points of $O$, which belong to $\Omega\triangle\cH$ or to the layer $-1<x_d<0$.
\end{proof}

\section{The lower bound}\label{sec:lower}
\begin{proposition}\label{prop:lower}
Let $R_n\to\infty$, and let $E_n$ be open sets with bounded volumes and $\one_{E_n}\to\one_E$ in $L^1_{\rm loc}(\R^d)$. Then $\liminf R_n^{1-d}\,\cX_\gamma(R_nE_n)\ge s_{\gamma,d}\,\Per(E)$.
\end{proposition}
\begin{proof}
We may assume that the limit inferior is finite, and by the choice of a subsequence that it is a limit. So $\cX_\gamma(R_nE_n)\le CR_n^{d-1}$, where in this proof $C$ may depend on the sequence.

\emph{Step 1, the perimeter.} Let $\eta\ge0$ be a smooth function with support in the unit ball and $\int\eta\dd x=1$, $\eta_n(x)=R_n^d\eta(R_nx)$, and $u_n=\one_{E_n}*\eta_n$. We have $\nabla u_n(x)=\int(\one_{E_n}(x-y)-\one_{E_n}(x))\nabla\eta_n(y)\dd y$. With Lemma~\ref{lem:surface}
\begin{equation}\label{eq:BV}
\begin{split}
 \norm{\nabla u_n}_1&\le CR_n^{d+1}\int_{\abs y\le1/R_n}\abs{E_n\triangle(E_n+y)}\dd y=CR_n^{1-d}\,V(R_nE_n)\le C ,\\
 \norm{u_n-\one_{E_n}}_1&\le CR_n^{-d}\,V(R_nE_n)\le CR_n^{-1} .
\end{split}
\end{equation}
So $u_n\to\one_E$ in $L^1_{\rm loc}$, and $\Per(E)\le\liminf\norm{\nabla u_n}_1<\infty$.

\emph{Step 2, a limit measure.} Let $\cD_{\theta,n}$ and $\cB_{\theta,n}$ be the objects of Section~\ref{sec:excess} for $\Omega=R_nE_n$ and $\Gamma_\theta=\Gamma_\Omega^\theta$. We define measures by
\[
 \mu_n(A)=R_n^{1-d}\int\int_{R_nA}\cD_{\theta,n}(x)\dd x\dd m_\gamma(\theta) .
\]
They are nonnegative, and $\mu_n(\R^d)=R_n^{1-d}\cX_\gamma(R_nE_n)\le C$. For a subsequence $\mu_n\to\mu$ vaguely, and $\mu(\R^d)\le\lim\mu_n(\R^d)$. By Lemma~\ref{lem:local} and \eqref{eq:rho}, and since $R_n^{d-2}\log R_n=o(R_n^{d-1})$,
\begin{equation}\label{eq:mu}
 \mu(f)=\lim_{n\to\infty}R_n^{1-d}\int\cB_{\theta,n}\big(f_n(\cdot/R_n)\big)\dd m_\gamma(\theta)\qquad\text{if }f_n\to f\text{ in }C_c^\infty(\R^d) .
\end{equation}

\emph{Step 3, a cube.} Let $x\in\R^d$, let $Q$ be the open cube with center $x$ and side $2r$ and with an axis in the direction of a unit vector $\nu$, and let $\cH_x=\{y:(y-x)\cdot\nu<0\}$. Let $\abs\cdot_Q$ be the maximum norm in the axes of $Q$. We claim that for all $0<\omega\le\frac14$ and $w\ge1$
\begin{equation}\label{eq:cube}
 \mu(Q)\ge s_{\gamma,d}\,\big(2(1-2\omega)r\big)^{d-1}-C_1\Big(\frac1w+\omega\Big)r^{d-1}-\frac{C_1w}{\omega r}\,\abs{Q\cap(E\triangle\cH_x)} ,
\end{equation}
where $C_1$ depends only on $d$ and $\gamma$. Let $\zeta\ge0$ be a smooth function with support in $\{\abs y_Q<\omega^2r/w\}$ and $\int\zeta\dd y=1$. For $(1-2\omega)r\le r'\le(1-\omega)r$ and $y$ in the support of $\zeta$ let $\varphi_{r',y}$ be the function $\varphi$ of Lemma~\ref{lem:cube} for the cube with center $R_n(x+y)$ and side $2S=2r'R_n$, with an axis in the direction $\nu$. Let $f_n(z)$ be the mean of $\varphi_{r',y}(R_nz)^2$ over $r'$, with the constant weight, and over $y$, with the weight $\zeta$. As $n\to\infty$ the $f_n$ converge in $C_c^\infty(\R^d)$ to
\[
 f(z)=\int\zeta(y)\,\frac1{\omega r}\int_{(1-2\omega)r}^{(1-\omega)r}\one\big(\abs{z-x-y}_Q<r'\big)\dd r'\dd y ,
\]
and $0\le f\le\one_Q$. By \eqref{eq:mu}, the linearity of $\cB_{\theta,n}$ and Lemma~\ref{lem:cube}, $\mu(Q)\ge\mu(f)$ is at least the limit inferior of the mean of
\[
 R_n^{1-d}\Big(s_{\gamma,d}\,(2r'R_n)^{d-1}-C\frac{(r'R_n)^{d-1}}w-C\,\abs{Z_{r',y}\cap(R_nE_n\triangle R_n(\cH_x+y))}-C\,w\,(r'R_n)^{d-2}\Big) .
\]
Here $Z_{r',y}$ is the layer of the points in the cube with a distance of less than $2w$ from its boundary, in the maximum norm. For fixed $y$ every point belongs to the layers for a part of at most $2w/(\omega rR_n)$ of the $r'$. So the mean of the volume is at most
\[
 \frac{2w}{\omega rR_n}\,R_n^d\Big(\abs{Q\cap(E_n\triangle\cH_x)}+C\,\frac{\omega^2r}w\,r^{d-1}\Big) .
\]
This proves \eqref{eq:cube}.

\emph{Step 4, the reduced boundary.} Let $\beta$ be the restriction of the $(d-1)$-dimensional Hausdorff measure to the reduced boundary $\partial^*E$. So $\beta(\R^d)=\Per(E)$. Let $g$ be the density of the part of $\mu$ that is absolutely continuous with respect to $\beta$. By the differentiation theorem we have for $\beta$-almost every $x$ and all measurable sets $A_r\subset B_{\sqrt d\,r}(x)$
\[
 \mu(A_r)=g(x)\,\beta(A_r)+o\big(\beta(B_{\sqrt d\,r}(x))\big)\qquad(r\to0) .
\]
Let $\nu$ be the outer normal of $E$ at $x\in\partial^*E$. By De Giorgi's theorem $\beta(B_{\sqrt d\,r}(x))\le Cr^{d-1}$ for small $r$, and for the cubes $Q$ in Step 3 $\beta(Q)=(2r)^{d-1}(1+o(1))$ and $\abs{Q\cap(E\triangle\cH_x)}=o(r^d)$. We insert this into \eqref{eq:cube}, divide by $(2r)^{d-1}$ and let first $r\to0$, then $w\to\infty$ and then $\omega\to0$. This gives $g(x)\ge s_{\gamma,d}$. So $\mu(\R^d)\ge\int g\dd\beta\ge s_{\gamma,d}\Per(E)$.
\end{proof}

The proof shows more. If $y_n^k\in\R^d$, $k=1,\dots,N$, are sequences with $\abs{y_n^k-y_n^l}\to\infty$ for $k\ne l$, and $\one_{E_n-y_n^k}\to\one_{E^k}$ in $L^1_{\rm loc}$ for every $k$, then
\begin{equation}\label{eq:profiles}
 \liminf_{n\to\infty}R_n^{1-d}\,\cX_\gamma(R_nE_n)\ge s_{\gamma,d}\sum_{k=1}^N\Per(E^k) .
\end{equation}
In fact, Lemma~\ref{lem:local} and Step 3 are invariant under translations. So for every $k$ the measures $\mu_n(\cdot+y_n^k)$ have a vague limit $\mu^k$ for a subsequence, with $\mu^k(\R^d)\ge s_{\gamma,d}\Per(E^k)$. For every $r$ the balls $B_r(y_n^k)$, $k=1,\dots,N$, are disjoint for large $n$, and so $\lim\mu_n(\R^d)\ge\sum_k\mu^k(B_r(0))$. Then we let $r\to\infty$.

\section{Proof of the theorems}\label{sec:proofs}
\begin{proof}[Proof of Theorem~\ref{thm:lsc}]
By \eqref{eq:scaling} this is Proposition~\ref{prop:lower} with $R_n=\lambda_n^{1/2}$ and $E_n=\Omega_n$. For the second claim we use Lemma~\ref{lem:flat}.
\end{proof}

If we use Theorem~\ref{thm:lsc} for a fixed bounded set with a Lipschitz boundary, for example for $B$, then \eqref{eq:FL} shows that $s_{\gamma,d}\le\frac14L_{\gamma,d-1}$. With Lemmas~\ref{lem:positive} and \ref{lem:flat} this proves the bounds for $s_{\gamma,d}$ and part (iii) of Theorem~\ref{thm:main}.

\begin{lemma}\label{lem:compact}
Let $R_n\to\infty$, and let $E_n$ be open sets of volume $1$ with $\limsup R_n^{1-d}\cX_\gamma(R_nE_n)\le s_{\gamma,d}\Per(B)$. Then $\inf_y\abs{E_n\triangle(B+y)}\to0$, and $R_n^{1-d}\cX_\gamma(R_nE_n)\to s_{\gamma,d}\Per(B)$.
\end{lemma}
\begin{proof}
It is enough to find such a subsequence of every subsequence. Let $u_n$ be the functions in Step 1 of the proof of Proposition~\ref{prop:lower}. We have $0\le u_n\le1$, $\norm{u_n}_1=1$ and $\norm{\nabla u_n}_1\le C$. Let $q=1+\frac1d$. By H\"older's and Sobolev's inequalities we have for every unit cube $W$
\[
 \int_Wu_n^q\dd x\le C\Big(\int_Wu_n\dd x\Big)^{1/d}\int_W(\abs{\nabla u_n}+u_n)\dd x .
\]
Here we wrote $u_n^q=u_n^{1/d}\,u_n$ and used the norms in $L^d$ and $L^{d/(d-1)}$ of the two factors. Let $0<\eta<1$, and consider the unit cubes $W$ with corners in $\Z^d$. At most $1/\eta$ of them satisfy $\int_Wu_n\ge\eta$. We sum the inequality over all other cubes. Since $\abs{u_n^q-\one_{E_n}}\le q\abs{u_n-\one_{E_n}}$, the part of $E_n$ in these cubes has a volume of at most $C\eta^{1/d}+o(1)$, by \eqref{eq:BV}. For a subsequence the number of the cubes with $\int_Wu_n\ge\eta$ does not depend on $n$, and the distance of any two of them is bounded or goes to infinity. So there are $N\le1/\eta$, sequences $y_n^1,\dots,y_n^N$ with $\abs{y_n^k-y_n^l}\to\infty$ for $k\ne l$, and a radius $r$ such that the volume of $E_n$ outside of the balls $B_r(y_n^k)$ is at most $C\eta^{1/d}+o(1)$. By \eqref{eq:BV} and the compactness of the embedding of $BV$ into $L^1_{\rm loc}$ we may assume that $\one_{E_n-y_n^k}\to\one_{E^k}$ in $L^1_{\rm loc}$ for every $k$. Let $v_k=\abs{E^k}$. Then $1-C\eta^{1/d}\le\sum_kv_k\le1$. By \eqref{eq:profiles} and the isoperimetric inequality
\[
 \Per(B)\ge\sum_k\Per(E^k)\ge\Per(B)\sum_kv_k^{1-1/d}\ge\Per(B)\,\frac{1-C\eta^{1/d}}{(\max_kv_k)^{1/d}} .
\]
So for every small $\eta$ and a subsequence there are $y_n$ such that $\one_{E_n-y_n}\to\one_{E'}$ in $L^1_{\rm loc}$ with $\abs{E'}\ge(1-C\eta^{1/d})^d$. We take a sequence $\eta\to0$ and a diagonal sequence. If $\eta$ is so small that these volumes are larger than $\frac12$, then the points $y_n$ for different $\eta$ have a bounded distance. So we can take the same $y_n$ for all $\eta$, and then $\abs{E'}=1$. Since the volumes converge, $\one_{E_n-y_n}\to\one_{E'}$ in $L^1(\R^d)$. By Proposition~\ref{prop:lower} $\Per(E')\le\Per(B)$, so $E'$ is a ball up to a set of measure zero, and the last claim follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By \eqref{eq:scaling} the claims (i) and (ii) are, with $R=\lambda^{1/2}$,
\begin{equation}\label{eq:inf}
 \inf_{\abs\Omega=R^d}\cX_\gamma(\Omega)=\big(s_{\gamma,d}\Per(B)+o(1)\big)R^{d-1} ,
\end{equation}
and the convergence of nearly optimal sets. The lower bound in \eqref{eq:inf} follows from Lemma~\ref{lem:compact}. For the upper bound let $\xi>0$, and let $\Pi$ be a convex polytope with $\abs\Pi=1$ and $\Per(\Pi)\le\Per(B)+\xi$. Let $\Omega_{R'}$ be the sets in Lemma~\ref{lem:positive}. There is $R'\le R$ with $R'\ge R-C$ and $R^d-CR^{d-1}\le\abs{\Omega_{R'}}\le R^d$, where $C$ may depend on $\xi$. Let $v=R^d-\abs{\Omega_{R'}}$, and let $\Omega$ be the union of $\Omega_{R'}$ and a cube of volume $v$ that is disjoint from it. The energies $\cX_\gamma$ of the two sets add up. For the cube we have $\cX_\gamma\le C(1+v)^{1-1/d}=o(R^{d-1})$, directly if $v<1$ and by Lemma~\ref{lem:polytope} for $\Pi=(0,1)^d$ and the cell with $K=\emptyset$ if $v\ge1$. So the left side of \eqref{eq:inf} is at most $(s_{\gamma,d}+\xi)(\Per(B)+\xi)R^{d-1}+o(R^{d-1})$, and $\xi$ is arbitrary. Now (ii) follows from Lemma~\ref{lem:compact}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sum}]
Let $\Lambda=(j/\rho_1)^{2/d}$ and $R=\Lambda^{1/2}$. As in the proof of Theorem~\ref{thm:remainder} $K_dj^{1+2/d}=\Lambda j-L_{1,d}\Lambda^{1+d/2}$. For $\abs\Omega=1$
\[
 \sum_{i\le j}\lambda_i(\Omega)\ge\Lambda j-S_1(\Omega,\Lambda)=K_d\,j^{1+2/d}+\Lambda\,\cX_1(R\Omega) .
\]
We have $\abs{R\Omega}=R^d$. By \eqref{eq:inf} this gives the lower bound for $M_j$, since $\Lambda R^{d-1}=(j/\rho_1)^{1+1/d}$. For the upper bound let $\xi>0$ and $\Pi$ be as in the last proof, and take a cell for $\gamma=1$ with $\Sigma\le(s_{1,d}+\xi)(2S)^{d-1}$. By Lemma~\ref{lem:polytope} there are $R'$ with $R-C\le R'\le R$, an open set $\Omega_{R'}$ and an admissible operator $\Gamma_1$ for it with $j-CR^{d-1}\le\Tr\Gamma_1\le j$ and $\cX_1(\Gamma_1,\Omega_{R'})\le(s_{1,d}+\xi)(\Per(B)+\xi)R^{d-1}+CR^{d-2}$. Let $n=j-\Tr\Gamma_1$. If $n>0$, let $n'$ be the smallest integer with $n'\ge n$, and add a disjoint cube of volume $n'/\rho_1$ and $n/n'$ times the projection onto its first $n'$ Dirichlet eigenfunctions. The contribution to $\cX_1$ is at most $C(1+n)^{1-1/d}=o(R^{d-1})$, by the elementary form of Weyl's law with a remainder for a cube. So we have an open set $\Omega$ of volume $V=R^d(1+\epsilon)$ with $\abs\epsilon\le CR^{-1}$, and an admissible operator $\Gamma$ with trace $j$ and
\[
 \sum_{i\le j}\lambda_i(\Omega)\le\int t\dd x=j-L_{1,d}V+\cX_1(\Gamma,\Omega)=\frac{j}{d+2}\,(d-2\epsilon)+\cX_1(\Gamma,\Omega) .
\]
Here we used $\rho_1R^d=j$. The set $V^{-1/d}\Omega$ has the volume $1$, and the sum of its first $j$ eigenvalues is the left side multiplied by $V^{2/d}=\Lambda(1+\frac{2\epsilon}d+O(R^{-2}))$. The terms of first order in $\epsilon$ cancel. So
\[
 M_j\le K_d\,j^{1+2/d}+\Lambda\,(s_{1,d}+\xi)(\Per(B)+\xi)R^{d-1}+o(\Lambda R^{d-1}) ,
\]
and $\xi$ is arbitrary. For the last claim the first inequality in this proof shows that $\cX_1(R\Omega_j)\le(s_{1,d}\Per(B)+o(1))R^{d-1}$, and we use Lemma~\ref{lem:compact}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}